\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Leb}{\mathcal{L}^1}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\Rf}{R^{\flat}}
\newcommand{\At}{\widetilde A}
\newcommand{\at}{\widetilde a}
\newcommand{\gr}{\varrho}
\newcommand{\Wd}{\mathcal W}
\newcommand{\Dd}{\mathbb D}
\newcommand{\zenododoi}{10.5281/zenodo.25671266}
\setlist{itemsep=2pt,topsep=4pt}

\title{Every barrier of the equilateral triangle\\ with side length $1$ has length at least $1.54$}
\author{Junhui Choi\thanks{Independent researcher. The proof, the certificate, the programs and the text were produced by the AI system Claude Opus 5.6 (Anthropic); see Section~\ref{sec:ai} for who did what. The certificate and the programs are available at \href{https://doi.org/\zenododoi}{doi:\zenododoi}.}}
\date{27 December 2026 \quad (version 1, not peer reviewed)}

\hypersetup{pdfauthor={Junhui Choi},pdftitle={Every barrier of the equilateral triangle with side length 1 has length at least 1.54}}

\begin{document}
\maketitle

\begin{abstract}
\noindent
A barrier, or opaque set, of a convex set in the plane is a set that meets every line that meets the convex set. The paper gives a computer-assisted proof that every barrier of the equilateral triangle with side length $1$ has length at least $1.54$, where length means one-dimensional Hausdorff measure. The barrier may be disconnected, it may leave the triangle, and no regularity is assumed. The classical lower bound is $3/2$ (Jones 1964). The largest other lower bounds found in a literature search between 24 and 27 December 2026 are $3/2+1.66\cdot10^{-4}$ (Tanaka, December 2026, checked in Lean), $3/2+1/5060$ (a preprint of November 2026) and $1.51653$, which is proposed in a draft of 26 December 2026 that has not been independently reviewed. The shortest known barrier has length $\sqrt3=1.7320\ldots$. The proof uses the star inequality of the author's paper on the unit disc, which compares parts of the barrier whose projections change places when the direction of the projection changes. Here the constants of this inequality depend on the direction through the support function of the triangle, and the inequality is averaged over all orthonormal bases. The bound then follows if a certain function of two elements of the barrier is bounded below by a positive constant. For a table of $5\,738\,688$ multipliers this is verified rigorously by two programs that were written separately. One of them does not depend on the accuracy of the elementary functions of a standard library. The proof, the certificate, the programs and the text were produced by an AI system, Claude Opus 5.6, in a project initiated and directed by the author, who has no mathematical training beyond school level and has not checked the mathematical argument. The result has not been peer reviewed. Some short parts of the written proof have been checked in Lean~4; the proof as a whole has not been formalized.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $T\subset\R^2$ be a closed equilateral triangle with side length $1$. A set $B\subset\R^2$ is called a \emph{barrier} or an \emph{opaque set} of $T$ if every line that meets $T$ also meets $B$. A barrier need not be connected, and parts of it may lie outside $T$. The \emph{length} $|B|$ of $B$ is its one-dimensional Hausdorff outer measure, so it is defined for every set. How short can a barrier be? One can think of a straight pipe that passes under a triangular field in an unknown position, and of trenches that are certain to hit it. Table~\ref{tab:bounds} lists the lower bounds that are relevant here. The shortest known barrier consists of the three segments from the centre of the triangle to its vertices (Figure~\ref{fig:intro}, left) and has length $\sqrt3=1.7320\ldots$. It is conjectured to be optimal, see \cite[Section 1]{Izumi} and \cite[Figure 2]{St}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.25,line cap=round]
\begin{scope}[scale=2.2]
\fill[gray!18] (0,0) -- (0.288675,0) -- (0.288675,0.5) -- cycle;
\draw[gray] (0.288675,-0.5) -- (0.288675,0.5) -- (-0.57735,0) -- cycle;
\draw[very thick] (0,0) -- (0.288675,0.5) (0,0) -- (0.288675,-0.5) (0,0) -- (-0.57735,0);
\node[right] at (0.288675,0.2) {$\Wd$};
\end{scope}
\begin{scope}[xshift=2.6cm,yshift=-0.9cm,scale=1.9]
\draw[gray] (-0.05,0) -- (1.85,0);
\draw[very thick] (0.25,0.85) -- (0.62,0.98) node[right] {$b$};
\draw[very thick] (0.85,0.25) -- (1.2,0.42) node[right] {$c$};
\draw[dashed] (0.435,0.915) -- (0.435,0) (1.025,0.335) -- (1.025,0);
\draw[dotted,thick] (0.435,0.915) -- (1.3658,0);
\end{scope}
\end{tikzpicture}
\caption{Left: the triangle $T$ and the shortest known barrier (thick). The part of the wedge $\Wd$ of Section~\ref{sec:cover} that lies in $T$ is shaded. Right: two parts $b$ and $c$ of a barrier and their projections to a horizontal line (dashed). If the direction of the projection is changed, the projection of a point moves with a velocity equal to its height. So the projection of $b$ moves faster than that of $c$, and for one direction (dotted) they coincide.}
\label{fig:intro}
\end{figure}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
lower bound & source & barriers & status \\ \midrule
$3/2$ & Jones 1964 \cite{Jones} & & journal \\
$3/2+5\cdot10^{-13}$ & Izumi 2016 \cite{Izumi} & countable unions of curves & journal \\
$3/2+1.66\cdot10^{-4}$ & Tanaka, December 2026 \cite{Tanaka} & countable unions of curves & Lean, registered \\
$3/2+1.66\cdot10^{-4}$ & Vu-Le, December 2026 \cite{VuLe} & countably rectifiable sets & Lean, registered \\
$3/2+1/5060$ & \cite{PSOK}, November 2026 & $\mathcal H^1$-measurable sets & preprint \\
$1.51653$ & \cite{GH}, December 2026 & arbitrary & draft \\
$1.54$ & this paper & arbitrary & certificate \\ \bottomrule
\end{tabular}
\caption{Lower bounds for the length of a barrier of the equilateral triangle with side length $1$. ``Registered'' means registered with the Palomar registry of Lean proofs. ``Draft'' means that the source calls itself a draft whose proofs still need an independent review. ``Certificate'' means that the proof depends on a computation for which data and programs are available. The results of other authors were not checked for this paper.}
\label{tab:bounds}
\end{table}

\begin{theorem}\label{thm:main}
Every barrier $B\subset\R^2$ of the equilateral triangle with side length $1$ satisfies $|B|\ge1.54$.
\end{theorem}

This paper continues the author's paper~\cite{Disc} on the unit disc. The star inequality (Proposition~\ref{prop:star}) and the inequality \eqref{eq:Klow} for the kernel are proved there. Their proofs do not involve the disc, and they are not repeated here. All parts that depend on the convex set are given here for the triangle.

\paragraph{Structure of the proof.}
\begin{enumerate}
\item It is enough to consider finite families of segments whose projections cover the projections of $T$ up to a small error (Section~\ref{sec:red}).
\item In a fixed direction the overlap of the projections is at most the total length of the projections minus the length of the projection of $T$. It is estimated from below. If two parts of the family have different heights, their projections move against each other when the direction changes (Figure~\ref{fig:intro}, right). Proposition~\ref{prop:star} bounds the amount of pairs that change places by the overlap during the motion.
\item We use this inequality for all orthonormal bases, with constants that depend on the basis through the support function of $T$, and take the average. This gives an inequality $\iint P(b,b')\,d\nu\,d\nu\le0$ for the arclength measure $\nu$ of the family, where $P$ is an explicit function of two elements and errors that tend to zero are neglected (Section~\ref{sec:avg}).
\item The projections must cover the projection of $T$ in every direction. These conditions are linear in $\nu$. We multiply them with nonnegative functions of a second element of the family and subtract them. The result is a function $\Phi(b,b')$ of two elements. If $\Phi$ is bounded below by a positive constant, no barrier is shorter than $1.54$ (Section~\ref{sec:cover}).
\item The multipliers are given by a table for elements in one sixth of the plane, and they are moved to the other elements by the symmetries of $T$ (Section~\ref{sec:cert}). For the lower bound of $\Phi$ the directions are reduced to finitely many (Section~\ref{sec:dir}). The remaining inequalities are checked by programs (Section~\ref{sec:comp}).
\end{enumerate}
Section~\ref{sec:prior} describes the relation to earlier work, and Section~\ref{sec:ai} the use of AI.

\section{The triangle and finite families of segments}\label{sec:red}

Let $e_\theta=(\cos\theta,\sin\theta)$ and $\pi_\theta(z)=z\cdot e_\theta$, and let $\Leb$ be Lebesgue measure on the line. We place $T$ such that its centre is the origin and its sides have the outer normals $e_0,e_{2\pi/3},e_{4\pi/3}$. The vertices have the directions $\pi/3,\pi,5\pi/3$. Let $a=\sqrt3/6$ and $R=1/\sqrt3$ be the radii of the inscribed and of the circumscribed circle, and let
\[
s(\alpha)=\max_{z\in T}z\cdot e_\alpha
\]
be the support function. Since the maximum is attained at a vertex, $s(\alpha)$ is $R$ times the cosine of the angle between $e_\alpha$ and the direction of the nearest vertex. This angle is at most $\pi/3$. Hence $a\le s\le R$, and $s$ is Lipschitz continuous with the constant $R\sin\frac\pi3=\frac12$. On each of the three arcs between the angles $0,\frac{2\pi}3,\frac{4\pi}3$ we have $s''=-s$, and at these three angles the slope of $s$ increases by $1$. The projection $\pi_\theta(T)$ is the interval $[-s(\theta+\pi),s(\theta)]$. Its length
\[
\ell(\theta)=s(\theta)+s(\theta+\pi)
\]
satisfies $\ell\le1$ and $\int_0^\pi\ell(\theta)\,d\theta=\int_0^{2\pi}s(\alpha)\,d\alpha=6R\sin\frac\pi3=3$, the perimeter of $T$. For $r\ge0$ let $rT=\{rz:z\in T\}$.

A \emph{family} $F$ is a finite collection of closed segments of positive length, in which segments may be repeated. $|F|$ is the sum of the lengths, and $\bigcup F$ is the union of the segments. The \emph{deficit} of $F$ is
\[
d(F)=\sup_\theta\,\Leb\bigl(\pi_\theta(T)\setminus\pi_\theta(\textstyle\bigcup F)\bigr).
\]
The deficit, the following lemma and its corollary are due to Kiderlen \cite[Section 2]{Kid}, who considers the square.

\begin{lemma}[Kiderlen {\cite[Lemma 2]{Kid}}]\label{lem:red}
Let $B$ be a barrier of $T$ with $|B|<\infty$. For every $\eps>0$ there is a family $F$ with $|F|\le|B|+\eps$ and $d(F)\le\eps$.
\end{lemma}

\begin{proof}
The proof in~\cite{Kid}, which is repeated in \cite[Lemma 2.1]{Disc}, uses only that the projections of the convex set are intervals whose end points depend continuously on the direction. So it applies to $T$. In short: by the Borel regularity of the Hausdorff measure there is a Borel barrier $B'\supset B$ with $|B'|=|B|$. It is divided into a countably $1$-rectifiable part $S$ and a purely $1$-unrectifiable part. The projections of the latter part are null sets for almost every direction by the theorem of Besicovitch and Federer \cite[Theorem 18.1]{Mattila}. So the projections of $S$ cover those of $T$ up to null sets for almost every direction. Up to a null set, $S$ is covered by countably many $C^1$ arcs \cite[3.2.29]{Federer}. Finitely many of their subarcs with a total length of at most $|B|+\eps$ suffice up to an error that is as small as we like, and they are replaced by inscribed polygons. For a finite family $\Leb(\pi_\theta(T)\setminus\pi_\theta(\bigcup F))$ is a continuous function of $\theta$, so the estimate holds for every $\theta$.
\end{proof}

\begin{corollary}[Kiderlen {\cite[Section 2]{Kid}}]\label{cor:red}
Let $m>0$. If there is an $\eps_0>0$ such that $d(F)\ge\eps_0$ for every family $F$ with $|F|=m$, then $|B|\ge m$ for every barrier $B$ of $T$.
\end{corollary}

\begin{proof}
Suppose that $|B|<m$, take $0<\eps<\min(\eps_0,m-|B|)$ and the family $F$ of Lemma~\ref{lem:red}, and add a segment of length $m-|F|>0$. The deficit does not increase, so there is a family of length $m$ with deficit less than $\eps_0$.
\end{proof}

\section{The star inequality}\label{sec:star}

Fix an orthonormal basis $(e,e^\perp)$ of $\R^2$. For a point $z$ put $u(z)=z\cdot e$ and $v(z)=z\cdot e^\perp$; we call $v(z)$ the \emph{height} of $z$. For a real number $k$ let
\[
p_k(z)=u(z)+k\,v(z),\qquad a_k(\tau)=|\tau\cdot(e+ke^\perp)| .
\]
The number $a_k(\tau)$ is the \emph{amplitude} of the unit vector $\tau$. We think of $k$ as a time; then the projection $p_k(z)$ moves with the velocity $v(z)$. Let $F$ be a family. The arclength measures of its segments add up to a measure $\nu=\nu_F$ of total mass $|F|$ on the set of all pairs $b=(z,\tau)$, where $z$ is a point and $\tau$ a unit vector; $\tau$ and $-\tau$ are identified. Such a pair is called an \emph{element}. Let $n_k(p)$ be the number of segments of $F$ that meet the line $\{p_k=p\}$, and
\[
E(k)=\int_\R(n_k-1)^+dp .
\]
Then $\int\chi(p)\,n_k(p)\,dp=\int\chi(p_k(z))\,a_k(\tau)\,d\nu$ for every Borel function $\chi\ge0$. We may cut the segments of $F$ into finitely many pieces; this does not change $\nu$, and it changes $n_k$ only at finitely many points.

Fix numbers $k_0<k_1$ and $h<0\le t_0$ and a positive smooth function $\lambda$ on $[k_0,k_1]$. After cutting, let $C$ (the \emph{centre}) and $L$ (the \emph{leaves}) be disjoint subfamilies of $F$ such that the heights of all points of $C$ lie in $[h,0]$ and the heights of all points of $L$ are at least $0$. A segment that lies entirely at height $0$ is not allowed in $C$. If $b\in L$ and $c\in C$ are points with $v(b)>v(c)$, then there is exactly one real number $k=k^*(b,c)$ with $p_k(b)=p_k(c)$. We write $a_k(b)$ and $a_k(c)$ for the amplitudes of the segments that contain $b$ and $c$, and we define the \emph{frozen amplitudes}
\begin{equation}\label{eq:frozen}
\at_k(c)=\min_{k\le k'\le k_1}a_{k'}(c),\qquad \At_k(b)=\min_{k\le k'\le k_1}\lambda(k')\,a_{k'}(b).
\end{equation}

\begin{proposition}[{\cite[Proposition 4.1]{Disc}}]\label{prop:star}
With $k^*=k^*(b,c)$,
\[
\int_L\int_C\one[k_0\le k^*\le k_1]\,\frac{\At_{k^*}(b)\,\at_{k^*}(c)}{\max(v(b),t_0)-h}\,ds_c\,ds_b\ \le\ \int_{k_0}^{k_1}\lambda(k)E(k)\,dk+\frac{\lambda(k_1)E(k_1)^2}{2(t_0-h)} .
\]
\end{proposition}

The pairs with $v(b)=v(c)$ form a null set and are omitted. This inequality holds for every family, every orthonormal basis, every position of the origin and every choice of $C$ and $L$ as above.

\section{Averaging over the bases}\label{sec:avg}

Fix constants $k_0<k_1$, $c_h>0$, $c_t\ge0$, $0<r_C\le c_h$, $r_L>0$ and $\gamma\ge0$, and let $\lambda(k)=e^{\gamma k}$. For $0\le\alpha<2\pi$ and $\sigma=\pm1$ we use the basis
\[
e^\perp=e_\alpha,\qquad e=e_{\alpha-\sigma\pi/2},
\]
and apply Proposition~\ref{prop:star} with
\begin{equation}\label{eq:ht}
h=h(\alpha)=-c_h\,s(\alpha+\pi),\qquad t_0=t_0(\alpha)=c_t\,s(\alpha).
\end{equation}
The centre consists of all elements with $z\in r_CT$ and $z\cdot e_\alpha<0$, and the leaves of all elements with $z\in r_LT$ and $z\cdot e_\alpha\ge0$. Before that we cut the segments at the boundaries of $r_CT$ and $r_LT$ and at the line $\{z\cdot e_\alpha=0\}$. The heights of the centre satisfy the condition of Section~\ref{sec:star}:

\begin{lemma}\label{lem:height}
If $z\in r_CT$, then $z\cdot e_\alpha\ge h(\alpha)$ for all $\alpha$.
\end{lemma}

\begin{proof}
$-z\cdot e_\alpha=z\cdot e_{\alpha+\pi}\le r_C\,s(\alpha+\pi)\le c_h\,s(\alpha+\pi)$, because $s\ge0$.
\end{proof}

The left-hand side of Proposition~\ref{prop:star} is an integral with respect to $\nu\otimes\nu$ over all pairs of elements that satisfy these conditions. It does not depend on the way in which the segments were cut, and the integrand is a bounded Borel function of $\alpha$ and the two elements. So we may take the average over $\alpha$.

With $k=\tan t$ we have $e+ke^\perp=\sqrt{1+k^2}\,e_\theta$ for $\theta=\alpha-\sigma\frac\pi2+\sigma t$. Hence $p_k(T)$ is an interval of length $\sqrt{1+k^2}\,\ell(\theta)$, and
\begin{equation}\label{eq:excess}
0\le E(k)=\int n_k\,dp-\Leb\{n_k\ge1\}\le\sqrt{1+k^2}\,\bigl(\mathsf e(\theta)+d(F)\bigr),\qquad\mathsf e(\theta)=\int|\tau\cdot e_\theta|\,d\nu-\ell(\theta).
\end{equation}
Let $\langle\cdot\rangle$ denote the average over $\alpha\in[0,2\pi)$ and $\sigma=\pm1$. Let $m>0$ and $|F|=m$. For fixed $k$ and $\sigma$ the angle $\theta$ runs through a full turn together with $\alpha$, so $\langle\mathsf e(\theta)\rangle=\frac2\pi m-\frac3\pi$. With
\[
\Lambda=\int_{k_0}^{k_1}\lambda(k)\sqrt{1+k^2}\,dk,\qquad G(\alpha)=\frac{\lambda(k_1)(1+k_1^2)}{c_t\,s(\alpha)+c_h\,s(\alpha+\pi)}
\]
the average of the right-hand side of Proposition~\ref{prop:star} is at most
\[
\Lambda\Bigl(\frac{2m-3}\pi+d(F)\Bigr)+\tfrac12\bigl\langle G(\alpha)\,(\mathsf e(\theta_1)+d(F))^2\bigr\rangle,\qquad\theta_1=\alpha-\sigma\tfrac\pi2+\sigma\arctan k_1 .
\]
For two unit vectors $\tau,\tau'$ let
\begin{equation}\label{eq:q}
\mathsf q(\tau,\tau')=\Bigl\langle G(\alpha)\Bigl(|\tau\cdot e_{\theta_1}|-\frac{\ell(\theta_1)}m\Bigr)\Bigl(|\tau'\cdot e_{\theta_1}|-\frac{\ell(\theta_1)}m\Bigr)\Bigr\rangle .
\end{equation}
Since $\nu$ has the mass $m$, $\langle G(\alpha)\,\mathsf e(\theta_1)^2\rangle=\iint\mathsf q(\tau,\tau')\,d\nu(b)\,d\nu(b')$. The average of the left-hand side is written as $\frac12\iint\overline K(b,b')\,d\nu(b)\,d\nu(b')$ with a symmetric function $\overline K\ge0$, which is computed below. If we multiply by a number $\mu>0$ and use $\iint d\nu\,d\nu=m^2$, we get the following inequality.

\begin{proposition}\label{prop:quad}
There is a number $C(m)$, which depends only on $m$ and the constants above, such that for every family $F$ with $|F|=m$
\[
\iint P(b,b')\,d\nu(b)\,d\nu(b')\le C(m)\,d(F),
\]
\[
P(b,b')=\tfrac12\mu\overline K(b,b')-\mu\Lambda\Bigl(\frac2{\pi m}-\frac3{\pi m^2}\Bigr)-\tfrac12\mu\,\mathsf q(\tau,\tau').
\]
\end{proposition}

\begin{proof}
It remains to consider the terms with $d(F)$. We have $(\mathsf e+d(F))^2\le\mathsf e^2+d(F)(2|\mathsf e|+d(F))$, $|\mathsf e|\le m+1$, $d(F)\le1$, and $G$ is bounded because $s\ge a>0$.
\end{proof}

\paragraph{The kernel.} Let $z\ne z'$ and let $\psi$ be the direction angle of $z-z'$. We write $x\times y=x_1y_2-x_2y_1$ and $\vartheta_i=\arctan k_i$. Suppose that $b=(z,\tau)$ is a leaf and $b'=(z',\tau')$ belongs to the centre, and that $p_k(z)=p_k(z')$ with $k=\tan t$. Then $z-z'$ is orthogonal to $e_\theta$ and $(z-z')\cdot e_\alpha>0$. This means $\alpha=\psi-\sigma t$. So for given elements and given $\sigma$ the meeting time $t$ determines the basis, and $|d\alpha|=dt$. The amplitude of $\tau$ at the time $\tan t'$ is $|\tau\times e_{\psi+\sigma(t'-t)}|/\cos t'$. The function $a_{k'}(\tau)$ is the absolute value of an affine function of $k'$, and $\lambda(k')a_{k'}(\tau)$ is log-concave on every interval on which this function has no zero. Therefore the minima in \eqref{eq:frozen} are attained at $k'=k$ or $k'=k_1$, or they are $0$. For $\sigma=\pm1$ put
\begin{align*}
\At^\sigma_\psi(\tau;t)&=\min\Bigl(\frac{\lambda(\tan t)\,|\tau\times e_\psi|}{\cos t},\ \frac{\lambda(k_1)\,|\tau\times e_{\psi+\sigma(\vartheta_1-t)}|}{\cos\vartheta_1}\Bigr),\\
\at^\sigma_\psi(\tau;t)&=\min\Bigl(\frac{|\tau\times e_\psi|}{\cos t},\ \frac{|\tau\times e_{\psi+\sigma(\vartheta_1-t)}|}{\cos\vartheta_1}\Bigr)
\end{align*}
if $\tau\times e_\psi$ and $\tau\times e_{\psi+\sigma(\vartheta_1-t)}$ do not have opposite signs, and $0$ otherwise. Let
\[
W_\alpha(z)=\max\bigl(z\cdot e_\alpha,\ c_t\,s(\alpha)\bigr)+c_h\,s(\alpha+\pi)
\]
be the denominator in Proposition~\ref{prop:star}, and
\begin{equation}\label{eq:kappa}
\mathsf k_\sigma(b,b')=\one[z\in r_LT,\ z'\in r_CT]\int_{\vartheta_0}^{\vartheta_1}\one\bigl[z\cdot e_{\psi-\sigma t}\ge0>z'\cdot e_{\psi-\sigma t}\bigr]\,\frac{\At^\sigma_\psi(\tau;t)\,\at^\sigma_\psi(\tau';t)}{W_{\psi-\sigma t}(z)}\,dt .
\end{equation}
For $\mathsf k_\sigma(b',b)$ the angle $\psi$ is replaced by $\psi+\pi$. Since $\langle\cdot\rangle$ is $\frac1{4\pi}\sum_\sigma\int_0^{2\pi}d\alpha$ and $|d\alpha|=dt$,
\begin{equation}\label{eq:K}
\overline K(b,b')=\frac1{4\pi}\sum_{\sigma=\pm1}\bigl(\mathsf k_\sigma(b,b')+\mathsf k_\sigma(b',b)\bigr).
\end{equation}

\section{Covering conditions}\label{sec:cover}

By the definition of the deficit, for all $p\in\pi_\theta(T)$ outside a set of measure at most $d(F)$ the line $\{z\cdot e_\theta=p\}$ meets a segment of $F$. So for every bounded Borel function $V\ge0$ on $\R$
\begin{equation}\label{eq:cover}
\int V(z\cdot e_\theta)\,|\tau\cdot e_\theta|\,d\nu=\int V(p)\,n(p)\,dp\ge\int_{-s(\theta+\pi)}^{s(\theta)}V(p)\,dp-\|V\|_\infty\,d(F),
\end{equation}
where $n(p)$ is the number of segments of $F$ that meet this line. This is the inequality \cite[(4)]{Kid}; the error term is also given there, in Section 6.

Let $\Dd$ be the group of the six isometries that map $T$ to itself. It is generated by the rotation by $2\pi/3$ about the origin and the reflection $(x,y)\mapsto(x,-y)$. For $g\in\Dd$ and an element $b=(z,\tau)$ let $gb=(gz,g\tau)$. The \emph{wedge}
\[
\Wd=\{r\,e_\varphi:\ r\ge0,\ 0\le\varphi\le\tfrac\pi3\}
\]
is a closed fundamental domain: every point is mapped into $\Wd$ by at least one element of $\Dd$, and by more than one element only if the point lies on an axis of a reflection.

Let $N_T$ be a positive integer and $\theta_l=(l+\frac12)\pi/N_T$ for $0\le l<N_T$. For every element $b=(z,\tau)$ with $z\in\Wd$ let $V_l(b;\cdot)\ge0$ be functions on the line, bounded and Borel measurable in all variables, and for an arbitrary element $b'=(z',\tau')$ put
\begin{equation}\label{eq:M0}
M_0(b,b')=\frac\pi{N_T}\sum_l\Bigl[V_l(b;z'\cdot e_{\theta_l})\,|\tau'\cdot e_{\theta_l}|-\frac1m\int_{-s(\theta_l+\pi)}^{s(\theta_l)}V_l(b;p)\,dp\Bigr].
\end{equation}
For every element $b$ we choose an element $g_b\in\Dd$ that maps the position of $b$ into $\Wd$ and that is a Borel measurable function of $b$, for example the first one with respect to a fixed order of $\Dd$, and define
\begin{equation}\label{eq:M}
M(b,b')=M_0(g_bb,g_bb')\qquad\text{for all elements }b,b'.
\end{equation}

\begin{proposition}\label{prop:cert}
Suppose that there is a $\kappa>0$ such that
\[
\Phi(b,b'):=P(b,b')-\tfrac12M(b,b')-\tfrac12M(b',b)\ge\kappa
\]
for all pairs of elements outside a set that is a null set for $\nu_F\otimes\nu_F$ for every family $F$. Then every barrier of $T$ has length at least $m$.
\end{proposition}

\begin{proof}
Let $|F|=m$. For fixed $b$ the family $g_bF$ has the same deficit as $F$, because $g_bT=T$. So \eqref{eq:cover} for $g_bF$ gives $\int M(b,b')\,d\nu(b')\ge-\pi\sup V\,d(F)$. Hence $\iint M\,d\nu\,d\nu\ge-C'd(F)$ with $C'=\pi m\sup V$. Together with Proposition~\ref{prop:quad} we get $\kappa m^2\le\iint\Phi\,d\nu\,d\nu\le(C(m)+C')\,d(F)$. So $d(F)$ is at least a positive number that does not depend on $F$, and Corollary~\ref{cor:red} applies.
\end{proof}

\section{The certificate}\label{sec:cert}

The certificate consists of the constants
\begin{equation}\label{eq:const}
\begin{gathered}
m=1.54,\quad k_0=-0.26,\quad k_1=0.25,\quad\gamma=0.65,\quad c_h=1.6,\quad c_t=0.6,\\
r_C=1.6,\quad r_L=2,\quad\mu=12.747755509,\quad N_T=36,
\end{gathered}
\end{equation}
and a table of $18\cdot6\cdot36\cdot36\cdot41=5\,738\,688$ numbers $V[n][x][j][l][q]\ge0$. All these numbers are stored as binary floating-point numbers and are used exactly as they are stored. The stored value of $m$ is larger than $1.54$ by about $3.6\cdot10^{-17}$, so the bound of Theorem~\ref{thm:main} follows. Appendix~\ref{app:format} describes the file.

We use the coordinates
\begin{equation}\label{eq:coord}
z=z(\gr,\xi)=(a\gr,\tfrac12\gr\xi),\qquad\gr\ge0,\quad0\le\xi\le1,
\end{equation}
for the points of $\Wd$. The point $z(\gr,\xi)$ lies on the boundary of $\gr T$, and $\xi=0$ and $\xi=1$ are the two boundary rays of $\Wd$. The table defines functions $V_l(b;p)$ for $b=(z,\tau)$, $z=z(\gr,\xi)\in\Wd$, in the following way. Let $\beta$ be the direction angle of $\tau$, which is only defined modulo $\pi$.
\begin{itemize}
\item \emph{Position.} The index $n$ belongs to one of the values
\[
\begin{gathered}
0,\ .25,\ .45,\ .62,\ .76,\ .87,\ .95,\ 1,\ 1.06,\ 1.14,\ 1.26,\ 1.42,\\
1.6,\ 1.60002,\ 1.8,\ 2,\ 2.00002,\ 2.6
\end{gathered}
\]
of $\gr$, and the index $x$ to $\xi=x/5$, $0\le x\le5$. We interpolate linearly in $\gr$ and in $\xi$ between neighbouring nodes. The pairs $1.6,1.60002$ and $2,2.00002$ describe jumps at $r_C=1.6$ and $r_L=2$. The first number of a pair belongs to the interval on its left, and this interval contains its end point $r_C$ or $r_L$. The second number belongs to the interval on its right and is treated as if it were $r_C$ or $r_L$: for $1.6<\gr\le1.8$ we interpolate between the values for $1.60002$ (at the position $1.6$) and for $1.8$, and for $2<\gr\le2.6$ between those for $2.00002$ (at the position $2$) and for $2.6$. For $\gr\ge2.6$ we take the values at $2.6$, which do not depend on $\xi$.
\item \emph{Direction.} The index $j$ belongs to the direction angle $\alpha_j=j\pi/36$, $0\le j<36$, and the row $36$ is the row $0$ again. If $\beta$ lies between $\alpha_j$ and $\alpha_{j+1}$ and $\tau=w_1e_{\alpha_j}+w_2e_{\alpha_{j+1}}$ with $w_1,w_2\ge0$, then we take $w_1$ times the value for $j$ plus $w_2$ times the value for $j+1$.
\item \emph{Line.} The index $q$ belongs to the knot $p_{l,q}=-s(\theta_l+\pi)+q\,\ell(\theta_l)/40$, $0\le q\le40$. We interpolate linearly between the knots. On the next interval of length $\ell(\theta_l)/40$ on both sides the function decreases linearly to $0$, and beyond it is $0$.
\end{itemize}

\paragraph{Symmetry.} $T$, the support function and the set of all orthonormal bases are invariant under $\Dd$ (a reflection exchanges $\sigma=1$ and $\sigma=-1$). Therefore
\begin{equation}\label{eq:inv}
P(gb,gb')=P(b,b')=P(b',b)\qquad\text{for }g\in\Dd .
\end{equation}
For elements $b_1,b_2$ with positions in $\Wd$ and $g\in\Dd$ let
\begin{equation}\label{eq:Phig}
\Phi_g(b_1,b_2)=P(b_1,g^{-1}b_2)-\tfrac12M_0(b_1,g^{-1}b_2)-\tfrac12M_0(b_2,gb_1).
\end{equation}
The first element is $b_1$, and the second one is $g^{-1}b_2$; its multipliers are read from the table at $b_2$.

\begin{lemma}\label{lem:sel}
Suppose that $\Phi_g(b_1,b_2)\ge\kappa$ for \emph{all} $g\in\Dd$ and all elements $b_1,b_2$ with positions $z_1,z_2$ in the \emph{closed} wedge $\Wd$ and $z_1\ne g^{-1}z_2$. Then $\Phi(b,b')\ge\kappa$ for all elements with different positions, for every choice of the group elements $g_b$ in \eqref{eq:M}.
\end{lemma}

\begin{proof}
Let $b_1=g_bb$, $b_2=g_{b'}b'$ and $g=g_{b'}g_b^{-1}$. Then $g^{-1}b_2=g_bb'$ and $gb_1=g_{b'}b$. By \eqref{eq:inv}, $P(b_1,g^{-1}b_2)=P(b,b')$, and by \eqref{eq:M}, $M_0(b_1,g^{-1}b_2)=M(b,b')$ and $M_0(b_2,gb_1)=M(b',b)$. So $\Phi(b,b')=\Phi_g(b_1,b_2)$.
\end{proof}

\begin{remark}\label{rem:axis}
A segment of a barrier can lie on an axis of a reflection, and for its elements there are two choices of $g_b$. If the element $b$ is parallel or orthogonal to the axis, both choices map it to the same element, but they map a second element $b'$ to two elements that are mirror images of each other. The table is not symmetric at $\xi=0$ and $\xi=1$, so the two values of $M(b,b')$ are different in general. In a sample of $1500$ pairs with an element on an axis the values of $\Phi$ for the different choices differed by up to $2.09$. Lemma~\ref{lem:sel} shows that this does no harm, because the two choices belong to different $g$, and all $g$ are checked. A program that uses the symmetry to omit some of these cases must require that the table is symmetric there. The first certificate that was found for the disc was invalid for a reason of this kind \cite[Remark 7.1]{Disc}.
\end{remark}

\begin{lemma}\label{lem:swap}
$\Phi_g(b_1,b_2)=\Phi_{g^{-1}}(b_2,b_1)$.
\end{lemma}

\begin{proof}
This follows from \eqref{eq:Phig} and $P(b_1,g^{-1}b_2)=P(gb_1,b_2)=P(b_2,gb_1)$.
\end{proof}

So it is enough to consider one of the two rotations by $\pm2\pi/3$, for all ordered pairs $(b_1,b_2)$. The identity and the three reflections satisfy $g=g^{-1}$. If $\Wd$ is divided into numbered closed cells, it is enough for these $g$ to consider the pairs for which the number of the cell of $b_1$ is at most that of the cell of $b_2$.

\section{Reduction to finitely many directions}\label{sec:dir}

Let $\delta=\pi/72$ and let $\tau_i=e_{i\delta}$, $0\le i\le72$; $\tau_{72}=-\tau_0$ belongs to the same line as $\tau_0$. We call the cone between $\tau_i$ and $\tau_{i+1}$ a \emph{sector}. Every sector lies between two neighbouring directions $\alpha_j$ of the table, and the elements of $\Dd$ map sectors to sectors (up to the sign of the vectors). If $\tau=u_1\tau_i+u_2\tau_{i+1}$ with $u_1,u_2\ge0$ is a unit vector, then
\begin{equation}\label{eq:sum}
1\le u_1+u_2\le\frac1{\cos(\delta/2)}.
\end{equation}

We extend all terms of $\Phi$ to vectors $\tau,\tau'$ of arbitrary length such that they are positively homogeneous of degree $1$ in each of them. With
\[
A(\tau,\tau')=\langle G(\alpha)|\tau\cdot e_{\theta_1}||\tau'\cdot e_{\theta_1}|\rangle,\quad B(\tau)=\Bigl\langle G(\alpha)\frac{\ell(\theta_1)}m|\tau\cdot e_{\theta_1}|\Bigr\rangle,\quad C_{\mathsf q}=\Bigl\langle G(\alpha)\frac{\ell(\theta_1)^2}{m^2}\Bigr\rangle
\]
we have $\mathsf q(\tau,\tau')=A(\tau,\tau')-B(\tau)|\tau'|-B(\tau')|\tau|+C_{\mathsf q}|\tau||\tau'|$. Let
\[
K=\tfrac12\mu\overline K\ge0,\qquad\kappa_0=-\mu\Lambda\Bigl(\frac2{\pi m}-\frac3{\pi m^2}\Bigr)-\tfrac12\mu\,C_{\mathsf q}.
\]
For our constants $\kappa_0=-3.0210\ldots$ is negative. Now fix $g\in\Dd$ and $z,z_2\in\Wd$ with $z\ne z':=g^{-1}z_2$, and consider $\Phi_g((z,\tau),(z_2,g\tau'))$ as a function of $\tau$ and $\tau'$. These are the directions of the elements at $z$ and at $z'$. We write $V_l(\tau;p)$ for the function $V_l((z,\tau);p)$ and $V'_l(\tau';p)$ for $V_l((z_2,g\tau');p)$. Then $\Phi_g=K+\mathsf R$ with
\begin{multline*}
\mathsf R(\tau,\tau')=\kappa_0|\tau||\tau'|-\tfrac12\mu A(\tau,\tau')+\tfrac12\mu\bigl(B(\tau)|\tau'|+B(\tau')|\tau|\bigr)\\
-\frac\pi{72}\sum_l\bigl[V_l(\tau;z'\cdot e_{\theta_l})\,|\tau'\cdot e_{\theta_l}|+V'_l(\tau';gz\cdot e_{\theta_l})\,|g\tau\cdot e_{\theta_l}|\bigr]
+\frac1{2m}\bigl(I(\tau)|\tau'|+I'(\tau')|\tau|\bigr),
\end{multline*}
where $I(\tau)=\frac\pi{36}\sum_l\int V_l(\tau;p)\,dp$ and $I'(\tau')=\frac\pi{36}\sum_l\int V'_l(\tau';p)\,dp$ with integrals over $\pi_{\theta_l}(T)$. Let
\begin{equation}\label{eq:W0}
W_0=\max_\alpha\frac1{c_t\,s(\alpha)+c_h\,s(\alpha+\pi)},\qquad G_0=\lambda(k_1)(1+k_1^2)W_0=\max G,\qquad e_B=\frac{G_0\,\delta^2}{2\pi m}.
\end{equation}
Between two neighbouring multiples of $\pi/3$ both $s(\alpha)$ and $s(\alpha+\pi)$ are given by one cosine each and are concave, so their combination is concave there, and $1/W_0$ is the smaller one of the values at $\alpha=0$ and $\alpha=\pi/3$. For two indices $i,j$ put
\begin{multline*}
\Rf(i,j)=\kappa_0-\tfrac12\mu A(\tau_i,\tau_j)+\tfrac12\mu\cos\tfrac\delta2\,\bigl[(B(\tau_i)-e_B)+(B(\tau_j)-e_B)\bigr]\\
-\frac\pi{72}\sum_l\bigl[V_l(\tau_i;z'\cdot e_{\theta_l})\,|\tau_j\cdot e_{\theta_l}|+V'_l(\tau_j;gz\cdot e_{\theta_l})\,|g\tau_i\cdot e_{\theta_l}|\bigr]
+\frac{\cos(\delta/2)}{2m}\bigl[I(\tau_i)+I'(\tau_j)\bigr].
\end{multline*}
Finally let
\begin{equation}\label{eq:eK}
e_K=\frac\mu{4\pi}L_1C_1W_0\delta^2,\quad L_1\ge\sup_{\vartheta_0\le t\le\vartheta_1}\frac{\lambda(\tan t)}{\cos t},\quad C_1\ge\sup_{\vartheta_0\le t\le\vartheta_1}\frac1{\cos t}.
\end{equation}

\begin{lemma}\label{lem:B}
If $\tau=u_1\tau_i+u_2\tau_{i+1}$ with $u_1,u_2\ge0$, then $B(\tau)\ge u_1(B(\tau_i)-e_B)+u_2(B(\tau_{i+1})-e_B)$.
\end{lemma}

\begin{proof}
Fix $\theta$ and let $x_1=|\tau_i\cdot e_\theta|$, $x_2=|\tau_{i+1}\cdot e_\theta|$. If $\tau_i\cdot e_\theta$ and $\tau_{i+1}\cdot e_\theta$ do not have opposite signs, then $|\tau\cdot e_\theta|=u_1x_1+u_2x_2$. Otherwise a direction orthogonal to $e_\theta$ lies in the sector, say at the angle $\varphi\in(0,\delta)$ from $\tau_i$. Then $x_1=\sin\varphi$, $x_2=\sin(\delta-\varphi)$, and
\[
u_1x_1+u_2x_2-|\tau\cdot e_\theta|=2\min(u_1x_1,u_2x_2)\le u_1\sin\varphi+u_2\sin(\delta-\varphi).
\]
If $\theta$ is uniformly distributed, so is $\varphi$ modulo $\pi$, and $\int_0^\delta(u_1\sin\varphi+u_2\sin(\delta-\varphi))\,d\varphi=(u_1+u_2)(1-\cos\delta)\le(u_1+u_2)\frac{\delta^2}2$. Since $0\le G\ell/m\le G_0/m$, the average of the loss is at most $\frac{G_0}m\cdot\frac1\pi(u_1+u_2)\frac{\delta^2}2=(u_1+u_2)e_B$.
\end{proof}

\begin{lemma}\label{lem:dir}
Let $\kappa_0\le0$, $B(\tau_i)\ge e_B$ for all $i$, $\vartheta_1-\vartheta_0<\frac\pi2$ and $\kappa>0$. Let $w=e_\psi$ be the unit vector in the direction of $z-z'$. Suppose that $\Rf(i,j)\ge\kappa$ for all $i,j$, or that the following two conditions hold.
\begin{description}[leftmargin=3.2em,style=nextline,font=\normalfont]
\item[(D1)] For all $i,j$ we have $\Rf(i,j)\ge\kappa$ or $\Rf(i,j)+K(\tau_i,\tau_j)-e_K\ge\kappa$.
\item[(D2)] If $w$ or $-w$ is equal to $v_1\tau_i+v_2\tau_{i+1}$ with $v_1,v_2\ge0$, then $v_1\Rf(i,j)+v_2\Rf(i+1,j)\ge\kappa$ and $v_1\Rf(j,i)+v_2\Rf(j,i+1)\ge\kappa$ for all $j$.
\end{description}
Then $\Phi_g((z,\tau),(z_2,g\tau'))\ge\kappa$ for all unit vectors $\tau,\tau'$.
\end{lemma}

\begin{proof}
\emph{The part $\mathsf R$.} Let $\tau=x_1\tau_i+x_2\tau_{i+1}$ and $\tau'=x'_1\tau_j+x'_2\tau_{j+1}$ be unit vectors with nonnegative coefficients. We show
\begin{equation}\label{eq:Rlow}
\mathsf R(\tau,\tau')\ge\sum_{a,b}x_ax'_b\,\Rf(i_a,j_b),\qquad i_1=i,\ i_2=i+1,\ j_1=j,\ j_2=j+1 .
\end{equation}
By \eqref{eq:sum}, $\sum x_a\ge1$, $\sum x'_b\ge1$, $1\ge\cos\frac\delta2\sum x_a$ and $1\ge\cos\frac\delta2\sum x'_b$. So $\kappa_0\ge\kappa_0\sum_{a,b}x_ax'_b$, because $\kappa_0\le0$. The function $A$ is sublinear in each variable. By Lemma~\ref{lem:B} and $B(\tau_i)\ge e_B$ we have $B(\tau)|\tau'|\ge\cos\frac\delta2\sum_bx'_b\sum_ax_a(B(\tau_{i_a})-e_B)$, and in the same way for $B(\tau')|\tau|$. On a sector $V_l(\tau;\cdot)$ and $V'_l(\tau';\cdot)$ are linear functions of the direction with nonnegative values, and $|\tau'\cdot e_{\theta_l}|$ and $|g\tau\cdot e_{\theta_l}|$ are sublinear. Finally $I(\tau)|\tau'|\ge\cos\frac\delta2\sum_bx'_b\sum_ax_aI(\tau_{i_a})$, and in the same way for $I'(\tau')|\tau|$. The sum of these inequalities is \eqref{eq:Rlow}. If $\Rf(i,j)\ge\kappa$ for all $i,j$, then $\mathsf R\ge\kappa$ and $\Phi_g\ge\kappa$, since $K\ge0$.

\emph{Decomposition.} Now assume (D1) and (D2). If $w$ or $-w$ lies in the interior of the sector of $\tau$, we divide the sector at this vector and keep the part that contains $\tau$. Let $e_1,e_2$ be the two unit vectors that span the sector or its part, and $\tau=u_1e_1+u_2e_2$. In the same way let $\tau'=u'_1e'_1+u'_2e'_2$. If one of these vectors is $\pm w=v_1\tau_i+v_2\tau_{i+1}$, we put $\Rf(\pm w,\cdot)=v_1\Rf(i,\cdot)+v_2\Rf(i+1,\cdot)$, and in the same way for the second variable. The right-hand side of \eqref{eq:Rlow} is bilinear, so $\mathsf R(\tau,\tau')\ge\sum_{a,b}u_au'_b\Rf(e_a,e'_b)$. Also $\sum u_a\ge1$ and $\sum u'_b\ge1$.

\emph{The part $K$.} For every set $\Sigma$ of pairs $(a,b)\in\{1,2\}^2$
\begin{equation}\label{eq:Klow}
K(\tau,\tau')\ge\sum_{(a,b)\in\Sigma}u_au'_b\,[K(e_a,e'_b)-e_K].
\end{equation}
This is the inequality (8.3) in \cite{Disc}. Its proof there uses only the following facts: $K$ is $\frac12\mu\cdot\frac1{4\pi}$ times a sum of four integrals over $t\in[\vartheta_0,\vartheta_1]$, for the two signs $\sigma$ and the two roles; the integrand is the product of the two amplitudes, which have the same form as here, and of a factor that does not depend on $\tau,\tau'$ and lies between $0$ and $W_0$; the vectors $\pm w$ do not lie in the interior of the cones spanned by $e_1,e_2$ and by $e'_1,e'_2$; these cones have an angle of at most $\delta$; and $\vartheta_1-\vartheta_0<\frac\pi2$. In our case the factor is the product of the indicator functions in \eqref{eq:kappa} and $1/W_{\psi-\sigma t}(z)$, and $W_\alpha(z)\ge c_ts(\alpha)+c_hs(\alpha+\pi)\ge1/W_0$.

\emph{Conclusion.} Let $\Sigma$ be the set of all pairs $(a,b)$ such that $e_a$ and $e'_b$ are vectors $\tau_i,\tau_j$ with $\Rf(i,j)<\kappa$. For these pairs $\Rf+K-e_K\ge\kappa$ by (D1). For the other pairs $\Rf(e_a,e'_b)\ge\kappa$: if $e_a$ and $e'_b$ are of the form $\tau_i,\tau_j$, by definition of $\Sigma$; if exactly one of them is $\pm w$, by (D2); and if both are, then $\Rf(\pm w,\pm w)$ is a combination of values in (D2) with nonnegative coefficients whose sum is at least $1$. So $\Phi_g\ge\kappa\sum_{a,b}u_au'_b\ge\kappa$.
\end{proof}

The proof shows that the set of pairs for which $K$ is used in (D1) is arbitrary. The programs decide this for each pair.

\section{The computation}\label{sec:comp}

By Proposition~\ref{prop:cert} and the Lemmas~\ref{lem:sel}, \ref{lem:swap} and~\ref{lem:dir}, Theorem~\ref{thm:main} follows if there is a $\kappa>0$ such that (D1) and (D2) hold, or $\Rf(i,j)\ge\kappa$ for all $i,j$, for the identity, one rotation and the three reflections $g$ and for all positions $z,z_2\in\Wd$ (with the restriction to ordered pairs of cells described after Lemma~\ref{lem:swap}), outside a set that is a null set for every $\nu_F\otimes\nu_F$. For each position there are $72\cdot72$ pairs of directions.

The pairs with $z=0$, $z'=0$ or $z=z'$ form such a null set. They can be left out, because the proof of Lemma~\ref{lem:sel} concerns each pair separately. The sets $\gr=r_C$ and $\gr=r_L$ do not, because a segment can lie on the boundary of $r_CT$ or $r_LT$. There the functions $V_l$ and the indicator functions in \eqref{eq:kappa} are equal to their limits from the inside, that is, from smaller values of $\gr$. We divide $\Wd$ into closed cells such that $r_C$ and $r_L$ are boundaries of cells. If the values on the boundary of a cell are taken as limits from this cell, then $\Rf$ and $K$ are continuous functions of the position on every pair of cells, up to the null set above. The programs consider closed boxes in these cells, so the values at $\gr=r_C$ and $\gr=r_L$ are covered by the cells inside. Near $z=z'$ the programs do not use $K$.

Two programs verify these conditions. They divide the set of all positions into boxes and compute rigorous lower bounds on every box.
\begin{itemize}
\item \texttt{tv} computes for each pair $(i,j)$ an affine lower bound for $\Rf$ and for $K$ on the box (Appendix~\ref{app:tv}). It contains its own functions for sine, cosine, arctangent and the exponential function, and it subtracts a number that is larger than a bound for all rounding errors. It was written by a separate AI session from the written proof only, before that session had seen the other programs for the triangle. The functions for sine, cosine and the exponential function, the form of the integral for $K$, the use of the concavity of the amplitudes in the direction and the chords in (D2) were taken from the program \texttt{nv} of~\cite{Disc}, which had been written in a similar way for the disc.
\item \texttt{vtri2} was written by the session that found the certificate (Appendix~\ref{app:v2}). It also uses affine bounds on boxes, but it computes them in a different way, it divides the domain differently, and it hands on lists of pairs that still have to be checked. It assumes that the elementary functions of the standard library have relative errors of at most $4\cdot2^{-53}$.
\end{itemize}
The two programs share no code. For publication the three files of \texttt{tv} were joined, and its entry point was changed such that it can also be compiled for other systems than Windows. In both programs the comments and messages were translated, commands and options that were only used for tests were removed, and the arguments are checked. In \texttt{vtri2} the decision for elements that are far away was changed in two places such that a value that is not a number counts as a failure. The computations are the same otherwise. Table~\ref{tab:runs} shows the results of the published versions.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
 & \texttt{tv} & \texttt{vtri2} \\ \midrule
parts of the domain & $21\,165$ & $1\,685\,720$ \\
boxes & $74\,110\,106$ & $105\,432\,588$ \\
parts that failed & $0$ & $0$ \\
verified with $\kappa=$ & $9.6\cdot10^{-4}$ & a positive number \\
processor time & 2.6 hours & 7.1 hours \\ \bottomrule
\end{tabular}
\caption{The two verifications of the certificate. Each program subtracts a number from every lower bound and requires the result to be positive. This number is $10^{-3}$ for \texttt{tv} and $10^{-7}$ for \texttt{vtri2}. The rounding errors are much smaller.}
\label{tab:runs}
\end{table}

\paragraph{Result.} The program \texttt{tv} accepts the certificate on the whole domain. The sum of the rounding errors is less than $4\cdot10^{-5}$ (Appendix~\ref{sec:tvround}), so the conditions of Lemma~\ref{lem:dir} hold with $\kappa=9.6\cdot10^{-4}$. This proves Theorem~\ref{thm:main}.

The certificate, both programs, scripts that repeat the two verifications and a script that gives altered certificates to both programs are available at \cite{data}.

\paragraph{A program that is not used.} The session that found the certificate had written another program for the triangle, which had also accepted the certificate. The separate session found that this program did not verify the inequalities for elements that are far away from the triangle: in the source code a loop followed a comment on the same line, so it was not compiled, and one term was missing. The program accepted a certificate for which $\Phi<0$ for some pairs of this kind. The tests with invalid certificates had not covered this region. We do not use this program. The two programs above reject that certificate; the archive contains this test.

\paragraph{How the certificate was found.} The constants \eqref{eq:const} and the multipliers were found by numerical optimization: the table was trained on random pairs of elements, and pairs for which $\Phi$ was small were added again and again. This part need not be trusted.

\section{Lean and tests}\label{sec:tests}

\paragraph{Lean.} Some parts of the written proof were formalized in Lean~4~\cite{Lean} with Mathlib~\cite{Mathlib}: (1) Lemma~\ref{lem:height}, and the formula for $s(\alpha)$ in Section~\ref{sec:red} for the directions near one of the vertices; (2) Lemma~\ref{lem:sel}, Lemma~\ref{lem:swap} and the reduction of the list of pairs after it, for an abstract group action under which $P$ and $M$ are invariant; (3) the inequality in the proof of Lemma~\ref{lem:B} after the integration over $\varphi$, for a continuous weight; (4) the inequality \eqref{eq:Rlow}, in which the sublinearity of $A$, $|\tau'\cdot e_{\theta_l}|$ and $|g\tau\cdot e_{\theta_l}|$ and the conclusion of Lemma~\ref{lem:B} are assumptions. Parts of the proofs that are quoted from~\cite{Disc} were formalized there \cite[Section 10]{Disc}. The formalization uses only the standard axioms. The reduction to families, the steps with integrals in Sections~\ref{sec:avg} and~\ref{sec:cover}, and the verification of the table are not formalized.

\paragraph{Tests.} The following tests are not part of the proof. They were made to find mistakes, with programs that were written separately from the two programs above. These test programs are not part of the archive. It contains a short program instead that evaluates $\Phi$ for given or random pairs of elements directly from the formulas in Sections~\ref{sec:avg} to~\ref{sec:cert}.
\begin{itemize}
\item $\Phi$ was computed from its definition, without the reduction to the wedge, Lemma~\ref{lem:dir} or boxes, for $17.2$ million pairs of elements, including a search for small values. The smallest value was $0.0151$.
\item Proposition~\ref{prop:star} with the constants \eqref{eq:ht} was tested with $53$ million evaluations for families of segments and bases that were chosen to make the quotient of the two sides large. No quotient was larger than $1$. If the centre lies on a side of $1.6\,T$, quotients occur that are equal to $1$ up to rounding, so the inequality is sharp.
\item For $14$ true barriers with lengths between $1.73$ and $24$ the signs $\iint P\le0$ and $\iint M\ge0$ were confirmed, where $m$ is the length of the barrier.
\item Families of total length $1.54$ were optimized to have a small deficit ($360$ million evaluations). The smallest deficit was $0.098$; the proof gives the much smaller bound $d(F)\ge3\cdot10^{-4}$ if one inserts the smallest value of $\Phi$ from above.
\item $60$ altered certificates were given to \texttt{tv}. It rejected $20$ of them while reading the file and $23$ others during the verification; for these $23$ a violated inequality was confirmed by a separate computation. The other $17$ contain small changes, and a search found no violated inequality for them. (They were not verified on the whole domain.)
\item For $260$ small boxes the largest $\kappa$ for which the conditions hold at $40$ points of the box was computed separately. If \texttt{tv} was asked to verify the conditions with a number that is larger by $10^{-5}$, it rejected all these boxes. In the same test with $80$ other boxes and $3\cdot10^{-5}$ the program \texttt{vtri2} rejected all boxes.
\end{itemize}

\section{Relation to earlier work}\label{sec:prior}

Jones~\cite{Jones} proved that half of the perimeter is a lower bound, by integrating the lengths of the projections over all directions (we know this paper from \cite{KMOP,KP}). Kawamura, Moriyama, Otachi and Pach \cite[Theorem 3]{KMOP} proved that for every convex set that is not a triangle the bound of Jones can be improved by a positive number. Triangles are the only convex sets that their theorem does not cover. The first improvement for the equilateral triangle is due to Izumi \cite[Theorem 1]{Izumi}. It holds for all barriers that are countable unions of curves of finite length, without any assumption on their shape or position. Izumi reads the bound of Jones as a dual solution of a linear programming relaxation. For barriers whose segments have only the three directions of the shortest known barrier, better weights on the directions prove that $\sqrt3$ is the smallest length in this class \cite[Section 3]{Izumi}. For barriers whose segments are parallel to the sides of the triangle, Izumi uses the lemma of \cite{KMOP} on two parts that face each other. In a general barrier every segment is replaced by two segments of one of these two classes, and the increase of the length is estimated. According to its description, the preprint of Nanami~\cite{Nanami} deduces from the bounds of Izumi and of Kawamura et al.\ that the bound of Jones can be improved for every convex body in every dimension. Tanaka~\cite{Tanaka} proved the bound $3/2+1.66\cdot10^{-4}$ in Lean for barriers that are countable unions of curves. Vu-Le~\cite{VuLe} registered the same number for countably rectifiable sets, whose length is measured by the Hausdorff measure; according to the registry the proof is adapted from~\cite{Tanaka}. A preprint of the project PSOK~\cite{PSOK}, which was put on GitHub on 29 November 2026, gives the bound $3/2+1/5060=1.50019\ldots$ for all sets that are measurable with respect to the one-dimensional Hausdorff measure. It estimates the overlap of the projections of the parts of the barrier near the two ends of each side. We found it in the last search before publication and have not checked its proof. A draft~\cite{GH}, which was put on GitHub on 26 December 2026, adapts the method of Wang~\cite{Wang} to general convex sets and proposes the bound $1.51653$ for arbitrary barriers of the equilateral triangle. It names no author, and it says that its proofs still need an independent review. We have not checked them. The certificate of this paper had been found before that draft was put online.

This work follows the author's papers on the unit square~\cite{Sq} and on the unit disc~\cite{Disc}, which use several ideas from Kiderlen's preprint~\cite{Kid} on the unit square. In detail:
\begin{itemize}
\item The deficit, Lemma~\ref{lem:red} with its proof and Corollary~\ref{cor:red} are from \cite[Section 2]{Kid} (Lemma 2 and the paragraph after it), formulated for the triangle. Kawamura et al.\ use a different reduction, which applies to countable unions of curves of finite length.
\item Proposition~\ref{prop:star} is from~\cite{Disc}. Its skeleton is the star inequality of~\cite{Sq}. The shears, the comparison of a centre with many leaves, the packing of projected mass and the counting of pairs that change their order are from \cite{Kid}; for finitely many intervals of equal length the packing and the counting occur already in the proof of \cite[Lemma 8 of the arXiv version]{KMOP}. A detailed comparison is given in \cite[Section 11]{Disc}.
\item The star inequality is averaged over all orthonormal bases. Averages over directions occur in \cite[Appendix D]{Kid}, \cite{Sq}, \cite[Section 2.5]{Now}, \cite{Disc} and \cite{Wang}, and Izumi~\cite{Izumi} integrates the projection conditions of the equilateral triangle over all directions with a weight that depends on the direction. In this paper the constants of the star depend on the basis through the support function of $T$.
\item The covering inequality \eqref{eq:cover} with test functions and its error term are from \cite[(4) and Section 6]{Kid}. Multipliers that depend on a second element of the barrier are the method of~\cite{Sq}. The use of multipliers itself is the usual duality of linear programming, which Izumi used for the barriers of the triangle.
\item The multipliers are given on a fundamental domain of the symmetry group of $T$ and are moved by the group. This was done for the square in~\cite{Sq}, and also in~\cite{Wang}.
\item The reduction to finitely many directions (Lemma~\ref{lem:dir}) is that of \cite[Section 8]{Disc}, with other terms that depend only on the directions.
\end{itemize}
We have not found a star inequality whose constants depend on the direction through the support function in the literature that we searched. This does not mean that it does not exist elsewhere.

The statements in this section were compared with the sources by two AI sessions that had not written them. The paper~\cite{Izumi} was read completely in its arXiv version. Of \cite{KMOP,Kid,Now,St,Wang} the parts were read that concern these statements. The draft~\cite{GH} was read, but its proofs were not checked, and of~\cite{Nanami} only the description in the Zenodo record was read. The sentences about~\cite{PSOK} were added later by the session that wrote this text; it read the statement and a part of the proof. The proof overview that accompanies~\cite{Tanaka} and the entries of~\cite{Tanaka,VuLe} in the registry were read, but not the Lean proofs. The references to theorems in the books \cite{Federer,Mattila} are quoted from \cite{Kid}.

The bounds in Table~\ref{tab:bounds} are the best ones that we found in searches between 24 and 27 December 2026 (Hexagon, Palomar, arXiv, Zenodo, GitHub and web search).

\section{Limits of the method}\label{sec:limits}

The value $1.54$ is not the limit of the method. Numerical experiments, which prove nothing, suggest that the method in its present form, with one centre and constants as in \eqref{eq:const}, can give about $1.545$. The distance to the length $\sqrt3$ of the shortest known barrier remains large. If the shortest known barrier is inserted into the averaged star inequality, the left-hand side is only about $17\%$ of the right-hand side. So this inequality is far from sharp for the barriers that matter, and we do not expect that this method can close the gap.

\section{Use of AI and the role of the author}\label{sec:ai}

\paragraph{What was done by AI.} The method, the proof, the certificate, the programs, the formalization, the tests and the text of this paper were produced by the AI system Claude Opus 5.6 (Anthropic), used through Claude Code from 24 to 27 December 2026. The work was divided among several sessions. A session is a separate conversation with the AI system. It knows the work of the other sessions only from files and from the messages that it receives. One session, the same as for the unit disc~\cite{Disc}, developed the method and wrote the proof, the certificate and the program \texttt{vtri2}. A separate session derived all steps of the proof again, formalized the parts named in Section~\ref{sec:tests}, wrote the program \texttt{tv} before it looked at the other programs for the triangle, made the tests of Section~\ref{sec:tests} and compared the statements about earlier work with the sources. It found no wrong conclusion in the proof. It found the mistake in the program that is described in Section~\ref{sec:comp}, a false statement about the elements on the axes of the reflections, whose consequence is nevertheless correct (Remark~\ref{rem:axis}), formulas with missing conditions, and places where the shares of Izumi, Kiderlen, Kawamura et al.\ and of the paper~\cite{Sq} were not described sufficiently. All this is corrected here. A third session coordinated the work, wrote this text and prepared the programs for publication.
A fourth session checked the text and the archive before publication. It read the paper without the earlier documents, confirmed its formulas with a program that it had written from the paper alone, compared the published programs with the original ones and ran them on samples of the domain, compiled the Lean files again, and compared the statements about earlier work with the sources. It found no mistake in the lemmas and propositions. It found that the draft~\cite{GH} was not mentioned, a false number in Appendix~\ref{app:v2}, and sentences that were unclear or incomplete; these are corrected here.

\paragraph{What was done by the author.} The author initiated the project of attacking open problems with AI and decided to work in parallel on three problems that the AI system had recommended. One of them was the problem of the barriers of the unit disc; the instructions for it, which were drafted by the AI system, named the equilateral triangle as a second goal. The author started the research session, the verification session and the session that checked this text on a personal computer (the instructions for all three were drafted by the AI system), suggested two ways of dividing the computing time among the projects, asked the AI system to choose and approved its choice, which gave priority to those closest to a result, approved the long computations of the research and of the verification, asked how far the method can go (Section~\ref{sec:limits}), asked that Lean be used in the verification where it is needed or recommended, agreed to the proposal of the AI system to write this paper and decided to publish it.

\paragraph{Limits.} The author has no mathematical training beyond school level and did not check the mathematical argument personally. The claim that the theorem is correct rests on the written proof and on the programs, which anyone can read and run. The proof and its verification were produced by the same AI model, so errors that this model tends to overlook could have remained undetected. No mathematician has reviewed the paper so far. Comments and corrections are welcome. Questions about the mathematics will be answered with the help of an AI system.

An AI system cannot take responsibility for a publication and is therefore not listed as an author.

\appendix

\section{Format of the certificate}\label{app:format}

The file \texttt{T154.bin} has $22\,955\,044$ bytes. Everything is little-endian without padding. The file contains, in this order:
\begin{enumerate}
\item eight bytes: the seven characters \texttt{OTRIA01} and a zero byte;
\item five integers with $32$ bits: $36$ (the number of rows $\alpha_j$), $36$ (test directions), $41$ (knots), $18$ (values of $\gr$) and $6$ (values of $\xi$);
\item nine double precision numbers: $m,k_0,k_1,\gamma,c_h,c_t,r_C,r_L,\mu$;
\item the $18$ values of $\gr$ and the $6$ values of $\xi$ as double precision numbers;
\item the multipliers $V[n][x][j][l][q]$ as single precision numbers, $0\le n<18$, $0\le x\le5$, $0\le j<36$, $0\le l<36$, $0\le q\le40$, where the last index changes fastest.
\end{enumerate}
The SHA-256 value of the file is
\begin{center}\small\texttt{8cf6744070430c098890f878768831509bffa24e0abc2db6a011ef08ab586807}.\end{center}

\section{The program \texttt{tv}}\label{app:tv}

We describe the lower bounds in \texttt{tv}. Let $\mathsf n(\xi)=(a,\frac12\xi)$, so that $z(\gr,\xi)=\gr\,\mathsf n(\xi)$. The first element has the position $z=\gr\,\mathsf n(\xi)$ and the direction $\tau_i$, the second one the position $z'=g^{-1}(\gr'\,\mathsf n(\xi'))$ and the direction $\tau_j$. Both directions are absolute angles in the frame of the first element. So the terms of $\Rf$ that depend only on the directions are the same for all $g$.

\subsection{Domain and boxes}\label{sec:tvdom}

The nodes of Section~\ref{sec:cert} divide $0\le\gr\le2.6$ into $15$ intervals (the two jumps are not counted) and $0\le\xi\le1$ into $5$. Let $S=9\cdot2.6$. The set of all pairs of positions is covered by cells of six types.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
type & coordinates & covers & $g$ \\ \midrule
0 & $(\gr,\xi,\gr',\xi')$ & $\gr,\gr'\le2.6$, not both $\le.25$ & five \\
1 & $(r,\xi,\gr',\xi')$, where $\gr=r\gr'$ & $\gr\le\gr'\le.25$ & five \\
2 & $(\gr,\xi,r,\xi')$, where $\gr'=r\gr$ & $\gr'\le\gr\le.25$ & five \\
3 & $(\gr,\xi,y',\xi')$, where $\gr'=S/(1-y')$ & $\gr\le2.6$, $\gr'\ge S$ & six \\
4 & $(y,\xi,y',\xi')$, where $\gr=\frac{2.6}{1-y}$, $\gr'=\frac{2.6}{1-y'}$ & $\gr,\gr'\ge2.6$ & five \\
5 & $(\gr,\xi,\gr',\xi')$, eight intervals for $\gr'$ & $\gr\le2.6\le\gr'\le S$ & six \\ \bottomrule
\end{tabular}
\end{center}
The last column gives the number of elements $g$ that are considered. If it is five, these are the identity, one rotation and the three reflections. For the types 0 to 2 all ordered pairs of cells are used for the rotation, and for the other elements the pairs described after Lemma~\ref{lem:swap}. For the types 3 and 5 the second element is always the one that is far away, so both rotations are needed. The value $y=1$ stands for the limit $\gr=\infty$. The intervals for $\xi$ contain $0$ and $1$, so an element on an axis is considered for both choices of $g_b$.

There are $21\,165$ cells ($17\,110$ of the types 0 to 2, $450$ of type 3, $5$ of type 4 and $3600$ of type 5). A box is given by integers that describe its position in the binary subdivision of a cell, and it is only divided into halves. For every cell the program adds the volumes of the accepted boxes as $128$-bit integers and checks that the sum is exactly the volume of the cell.

Let $x_1,\dots,x_4\in[-1,1]$ be the coordinates in a box relative to its centre, in units of the half widths $h_1,\dots,h_4$. For all $i,j$ the program computes numbers such that on the whole box
\begin{equation}\label{eq:affine}
\Rf(i,j)\ge c+\sum_kg_kx_k ,
\end{equation}
and in the same way for $K(\tau_i,\tau_j)$. The minimum of the right-hand side is $c-\sum_k|g_k|$. The slopes $g_k$ may be arbitrary numbers; all errors are subtracted from $c$.

\subsection{\texorpdfstring{The part $\Rf$}{The part R}}\label{sec:tvR}

Let $J=\cos(\delta/2)/(2m)$. Then
\[
\Rf(i,j)=D(i,j)+J\,[I(\tau_i)+I'(\tau_j)]-\tfrac\pi{72}(Q_1+Q_2),
\]
\[
Q_1=\sum_lV_l(\tau_i;z'\cdot e_{\theta_l})\,|\tau_j\cdot e_{\theta_l}|,\qquad Q_2=\sum_lV'_l(\tau_j;gz\cdot e_{\theta_l})\,|g\tau_i\cdot e_{\theta_l}|,
\]
where $D(i,j)$ contains the terms that depend only on the directions.
\begin{enumerate}
\item \emph{Position on the line.} We have $z'\cdot e_{\theta_l}=\gr'\,\mathsf n(\xi')\cdot ge_{\theta_l}$ and $gz\cdot e_{\theta_l}=\gr\,\mathsf n(\xi)\cdot g^{-1}e_{\theta_l}$, and the angles of $g^{\pm1}e_{\theta_l}$ are multiples of $\delta$. Let $q=40\,(p+s(\theta_l+\pi))/\ell(\theta_l)$ be the position $p$ in units of the distance of two knots. So the knots are the integers $0,\dots,40$, and $V_l=0$ for $q\le-1$ and $q\ge41$. Since $q$ is a bilinear function of the coordinates $\gr$ and $\xi$ of the element that is seen, it is an affine function of these coordinates plus a remainder, which is at most the largest absolute value of the mixed term.
\item \emph{The multipliers.} Let $x_1,x_2$ be the coordinates of the element $b$ to which $V_l$ belongs. On a cell $V_l=V_c(q)+V_1(q)x_1+V_2(q)x_2+V_{12}(q)x_1x_2$ with four piecewise affine functions of $q$. Let $[q_-,q_+]$ contain all values of $q$ on the box, let $q_c$ be the value at the centre, and let $\mathcal P$ consist of $q_-$, $q_+$ and the integers between them. Let $u$ be the slope of the chord of $V_c$ on this interval. Then for all numbers $\bar v_1,\bar v_2$
\begin{multline*}
V_l\le\max_{\mathcal P}\,[V_c(q)-u(q-q_c)]+u(q-q_c)+\bar v_1x_1+\bar v_2x_2\\
+\max_{\mathcal P}|V_1-\bar v_1|+\max_{\mathcal P}|V_2-\bar v_2|+\max_{\mathcal P}|V_{12}|,
\end{multline*}
because a piecewise affine function has its maximum in $\mathcal P$. For $q-q_c$ in the second term the affine function from 1.\ is inserted, and $|u|$ times its remainder is added. If the element that is seen has the coordinate $y$ or $y'$ (types 3 and 4), then $u=0$ is used, and $[q_-,q_+]$ contains the values for all points of the box, possibly up to infinity.
\item \emph{The sum over $l$.} These bounds are multiplied with the numbers $|\tau_j\cdot e_{\theta_l}|=|\cos(\theta_l-j\delta)|\ge0$ and added. As a function of $l$ the cosine changes its sign at most once, so the sums for all $j$ are obtained from partial sums.
\item \emph{The integrals.} $I$ and $I'$ are bilinear in $\gr$ and $\xi$. The absolute value of the mixed term is subtracted.
\item \emph{Directions between two rows.} For odd $i$ we have $\tau_i=\frac{\sin\delta}{\sin2\delta}(\tau_{i-1}+\tau_{i+1})$, and the values are combined with these weights.
\item \emph{Types 1 and 2.} The bounds are first computed for $\gr$ and $\gr'$. Then the product $\gr=r\gr'$ (or $\gr'=r\gr$) is expanded, and its quadratic part is bounded by its largest absolute value.
\end{enumerate}

\subsection{The direction of the connecting line and (D2)}\label{sec:tvdir}

We use complex numbers. Let $\mathsf v=z-z'$; for the types 1 and 2 it is divided by the larger one of $\gr$ and $\gr'$, which does not change its direction. Let $\mathsf v_c$ be the value at the centre of the box and $d=|\mathsf v_c|$. Then $\mathsf v=\mathsf v_c+\sum_k\mathsf v_kx_k$ plus a remainder of at most $\frac12(h_1h_2+h_3h_4)$ in the case of type 0. If $|\mathsf v-\mathsf v_c|\le\hat\epsilon d$ with $\hat\epsilon\le\frac12$, then
\[
\Bigl|\psi-\psi_c-\operatorname{Im}\frac{\mathsf v-\mathsf v_c}{\mathsf v_c}\Bigr|=\Bigl|\operatorname{Im}\Bigl(\log\Bigl(1+\frac{\mathsf v-\mathsf v_c}{\mathsf v_c}\Bigr)-\frac{\mathsf v-\mathsf v_c}{\mathsf v_c}\Bigr)\Bigr|\le\frac{\hat\epsilon^2}{2(1-\hat\epsilon)} .
\]
So $\psi-\psi_c=\sum_k\psi_kx_k$ plus a bounded remainder, where $\psi_k=(\mathsf v_c\times\mathsf v_k)/d^2$. Let $h_\psi$ be the resulting bound for $|\psi-\psi_c|$. If $d<10^{-3}$, $\hat\epsilon>\frac12$ or $h_\psi>0.2$, or if one of the angles $\varphi-\psi$ and $\varphi'-\psi$ of Appendix~\ref{sec:tvK} can vary by more than $0.3$, the program does not use $K$ and requires $\Rf(i,j)\ge\kappa$ for all $i,j$. For the types 3 to 5 it never uses $K$.

For (D2) let $\mathsf w(\zeta)=\mathsf w_c+\zeta\mathsf w_c^\perp$, where $\mathsf w_c=e_{\psi_c}$ and $\zeta=\tan(\psi-\psi_c)$. On every sector $\Rf(\cdot,j)$ is extended linearly, so $\zeta\mapsto\Rf(\mathsf w(\zeta),j)$ is piecewise affine. On the interval $|\zeta|\le\tan h_\psi$ the chord between the two ends, minus the sum of the amounts by which the function lies below the chord at the directions $\tau_i$ in between, is a lower bound. Then $\zeta$ is replaced by $\sum_k\psi_kx_k$ with an error of at most $0.4\,h_\psi^3$ plus the remainder above. The numbers that are subtracted from the bounds are multiplied by the sum of the coefficients of $\mathsf w(\zeta)$ at the ends of the interval. This sum is at least the length of $\mathsf w(\zeta)$ for all $\zeta$ in the interval. So the condition (D2) for the unit vector follows if the result is positive. If $K$ is used for at least one pair $(i,j)$, then (D2) is verified for both elements.

\subsection{\texorpdfstring{The part $K$}{The part K}}\label{sec:tvK}

With $k=\tan t$ the integral \eqref{eq:kappa} becomes an integral over $k$. Since $dt=dk/(1+k^2)$ and each amplitude contains a factor $\sqrt{1+k^2}$,
\begin{equation}\label{eq:Kk}
K(\tau_i,\tau_j)=\frac\mu{8\pi}\sum_{\sigma=\pm1}\int\bigl[\mathsf A_i(k)\mathsf B_j(k)\,\Gamma_1(k)+\mathsf B_i(k)\mathsf A_j(k)\,\Gamma_2(k)\bigr]dk,
\end{equation}
where $\mathsf A_i=\min(\lambda(k)|f_i|,\lambda(k_1)|\ell_i|)$ and $\mathsf B_i=\min(|f_i|,|\ell_i|)$ with
\[
f_i=\sin(\psi-i\delta),\qquad\ell_i=\frac{N_i}{1+k^2},\qquad N_i=(1+kk_1)f_i+\sigma(k_1-k)\cos(\psi-i\delta),
\]
and $\mathsf A_i=\mathsf B_i=0$ if $f_i$ and $\ell_i$ have opposite signs. With $\hat\alpha=\psi-\sigma\arctan k$ the weights are
\[
\Gamma_1=\frac1{\max(z\cdot e_{\hat\alpha},c_t\,s(\hat\alpha))+c_h\,s(\hat\alpha+\pi)},\qquad \Gamma_2=\frac1{\max(-z'\cdot e_{\hat\alpha},c_t\,s(\hat\alpha+\pi))+c_h\,s(\hat\alpha)} .
\]
$\Gamma_1$ belongs to the case that the first element is the leaf and is only used if the whole cells of the two elements lie in $r_LT$ and in $r_CT$, and in the same way for $\Gamma_2$. The interval of integration is the set of all $k\in[k_0,k_1]$ with $z\cdot e_{\hat\alpha}>0>z'\cdot e_{\hat\alpha}$ for both weights. It is divided by a fixed grid with $8$ or $12$ intervals.
\begin{enumerate}
\item \emph{Amplitudes.} For fixed $k$ the functions $f_i$ and $\ell_i$ are sinusoidal in $\psi$. On an interval without zeros $|f_i|$ and $|\ell_i|$ are concave, and so are $\mathsf A_i$ and $\mathsf B_i$. For fixed $\psi$ the second derivatives of $\lambda|f_i|$ and $|\ell_i|$ with respect to $k$ are bounded above by explicit numbers. Consider a grid interval of length $\omega$ and the interval $[\psi_-,\psi_+]$ of all directions on the box. If $f_i$ and $\ell_i$ have the same sign at the four corners, and $f_i$ has the same sign at $\psi_-$ and $\psi_+$, then $\mathsf A_i$ is at least the bilinear interpolation of its values at the corners minus $\omega^2/8$ times the bound for the second derivatives, and in the same way for $\mathsf B_i$. If one of these conditions fails, or if one of the values at the corners is smaller than the number that is subtracted, $0$ is used. So the lower bounds for the amplitudes are nonnegative and may be multiplied.
\item \emph{Weights.} The denominators are bounded above by affine functions of $\hat\alpha$ and of the position. For $s$ the tangent is used if the maximum over the vertices is attained at the same vertex at both ends of the interval for $\hat\alpha$, and otherwise the chord plus $\frac12H^2R$, where $H$ is the half length of this interval. For $z\cdot e_{\hat\alpha}$ the tangent and a remainder are used, and for the maximum of two such functions the chord of $x\mapsto\max(x,0)$. If $U$ is the resulting affine function and $U_*$ its value at the centre, then $1/U\ge2/U_*-U/U_*^2$.
\item \emph{Integration over a grid interval.} The lower bounds for the two amplitudes and the weight are affine in $\psi$, in the position and in $k$ (the amplitudes also contain a mixed term), and they are multiplied. Terms that are odd in $k$ relative to the midpoint have the integral $0$. All terms in which two or more variations are multiplied are bounded by products of their largest absolute values and subtracted.
\item \emph{The ends of the interval of integration.} Let $\varphi$ and $\varphi'$ be the polar angles of $z$ and $z'$. The sign of $z\cdot e_{\hat\alpha}$ depends only on $\varphi-\psi$ and $k$, and it changes at $k=\sigma\cot(\varphi-\psi)$; the same is true for $z'$ and $\varphi'$. The grid points at which both conditions hold for all points of the box follow each other, and the intervals between them are used completely. Between the last one of them and the end of the interval of integration there is a piece. Its length is at least an affine function of the $x_k$ minus a remainder; here $(\cot)''=2\cot(1+\cot^2)$ and $\varphi=\arctan(\sqrt3\,\xi)$ (up to the action of $g$) with $|\varphi''|\le2$ are used. If the end can leave $[k_0,k_1]$ within the box, the length is the minimum of this function and a constant, and the chord of this concave function is used. On the piece the amplitudes and the weights are bounded as before. The integrand is nonnegative, so omitting a piece still gives a lower bound.
\end{enumerate}
The sum over the grid intervals and pieces and the expansion of $\psi-\psi_c$ in Appendix~\ref{sec:tvdir} give an affine lower bound for $K(\tau_i,\tau_j)$, which is added to \eqref{eq:affine} for the pairs with $c-\sum|g_k|\le0$.

\subsection{Quadrature, rounding errors and input}\label{sec:tvround}

\emph{Quadrature.} The numbers $A(\tau_i,\tau_j)$, $B(\tau_i)$ and $C_{\mathsf q}$ are integrals over $\theta_1$. The integrands have kinks only if $\theta_1$ is a multiple of $\delta$ (zeros of $\tau_i\cdot e_{\theta_1}$ and kinks of $\ell$) or if $\alpha$ is a multiple of $\pi/3$ (kinks of $G$). The program divides the circle at all these points, which gives $150$ intervals of length at most $\delta$ for each of the two signs $\sigma$, and uses Gauss quadrature with four nodes on each. On such an interval the integrand is the restriction of a holomorphic function. Its denominator $c_t\,s(\alpha)+c_h\,s(\alpha+\pi)$ is a sinusoidal function with an amplitude of at most $(c_t+c_h)R<1.28$, and it is at least $1/W_0>0.808$. So in the complex disc of radius $0.2$ around a point of the interval its absolute value is at least $0.808-1.28(e^{0.2}-1)>0.52$, and the integrand is at most $2.6$ in absolute value. By Cauchy's inequality its eighth derivative is at most $8!\cdot2.6/0.2^8<4.2\cdot10^{10}$. The error of the quadrature on an interval of length $L$ is at most $\frac{L^9(4!)^4}{9(8!)^3}$ times this number, hence at most $1.4\cdot10^{-11}$. So the error of each of the numbers $A(\tau_i,\tau_j)$, $B(\tau_i)$ and $C_{\mathsf q}$ is at most $4\cdot10^{-10}$, and that of $D(i,j)$ is at most $1.1\cdot10^{-8}$.

\emph{Rounding errors.} The program uses IEEE arithmetic with rounding to nearest, in double precision except for the amplitudes and the products in $K$, which are computed in single precision. The functions $\sin$ and $\cos$ for $|x|\le0.8$ and $\exp$ and $\arctan$ for $|x|\le\frac12$ are computed from power series. The omitted terms are smaller than $10^{-22}$, and the total error is less than $10^{-15}$. The trigonometric functions of the other angles follow from symmetries and addition theorems. The elementary functions of the standard library are not used; the square root is correctly rounded by the IEEE standard. All multipliers are less than $9.73$.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
quantity & bound for the absolute error \\ \midrule
$\cos n\delta$, $\sin n\delta$ & $10^{-15}$ \\
position $q$ on a line & $10^{-12}$ \\
upper bounds for $V_l$ and their slopes & $10^{-13}$ \\
$Q_1$, $Q_2$ and their slopes & $5\cdot10^{-12}$ \\
$D(i,j)$, with the error of the quadrature & $1.2\cdot10^{-8}$ \\
$\psi_c$ and $\psi_k$ (for $d\ge10^{-3}$) & $10^{-12}$ \\
$K$ and its slopes (single precision) & $3\cdot10^{-5}$ \\
values in (D2) & $10^{-6}$ \\ \bottomrule
\end{tabular}
\end{center}
Larger numbers are included in the remainders for $q$ and $\psi$ ($10^{-11}$ and $10^{-10}$). The errors of every final inequality add up to less than $4\cdot10^{-5}$. The program subtracts $10^{-3}$ from every final lower bound. A box is accepted only if the comparison ``bound $>0$'' is true, so a value that is not a number counts as a failure.

\emph{Input.} When the certificate is read, the program checks the header and the length of the file, that all numbers are finite, $0\le V\le100$, that the nodes for $\gr$ start with $0$ and increase, that those for $\xi$ increase from $0$ to $1$, that jumps do not follow each other and do not occur at the ends, that the values at the last node do not depend on $\xi$, $k_0<k_1$, $|k_0|,|k_1|\le\frac12$, $0\le\gamma\le1$, $c_h>0$, $c_t\ge0$, $0<r_C\le c_h$, $r_L>0$, $\mu>0$, $\vartheta_1-\vartheta_0\le\frac\pi4$, $\kappa_0\le0$ and $B(\tau_i)>e_B$ for all $i$. It decides with integer arithmetic whether $m\ge1.54$. It does not require that the table is symmetric for $\xi=0$ and $\xi=1$, because this is not needed (Remark~\ref{rem:axis}).

\section{The program \texttt{vtri2}}\label{app:v2}

The program \texttt{vtri2} uses the same conditions (D1) and (D2) and its own bounds. It also bounds the values on a box by affine functions of the coordinates $(\gr,\xi,\gr',\xi')$ relative to the centre.

\paragraph{The part $\Rf$.} Let $[p_-,p_+]$ contain the positions $p=z'\cdot e_{\theta_l}$ for all points of the box. For fixed $p$ the function $V_l$ is bilinear in the coordinates of the element to which it belongs, and for a fixed position it is piecewise affine in $p$. So for any slopes $u,g_1,g_2$ the smallest number $c$ with $V_l\le c+u\,(p-p_c)+g_1x_1+g_2x_2$ on the whole box is the maximum over finitely many points, namely the four corners for the position and $p_-$, $p_+$ and the knots between them for $p$. The slopes of chords are used. If an end of $\pi_{\theta_l}(T)$ lies between $p_-$ and $p_+$, the function $V_l$ is replaced by the function that keeps the value of this end outside $\pi_{\theta_l}(T)$. It is not smaller than $V_l$, which decreases to $0$ there. The factors $|\tau_j\cdot e_{\theta_l}|$ are constants. The integral of $V_l$ is bilinear in the position, and its mixed term is subtracted. The numbers $A$, $B$ and $C_{\mathsf q}$ of Section~\ref{sec:dir} are computed by Gauss quadrature with five nodes between neighbouring points of a grid that contains all kinks; the intervals have a length of at most $\delta/8$.

\paragraph{The part $K$.} The variation $\omega$ of the direction of the connecting line is bounded as in Appendix~\ref{sec:tvdir}, and that of the polar angles by the second derivative of the arctangent. For each $\sigma$ the program determines an interval of times that belongs to the interval of integration for all points of the box and divides it into small intervals. On each of them an amplitude is at least the minimum of multiples of two sines (the function $\lambda(\tan t)/\cos t$ is increasing on $[\vartheta_0,\vartheta_1]$, which the program checks). If the signs of the sines do not change, this minimum is a concave function of $\omega$, and its chord is used; otherwise $0$. The denominator $W$ is bounded above by an affine function of $\omega$ and the position, or by a constant if $s$ has a kink in the range of angles or if it is not decided which term of the maximum is larger. The product of the three affine bounds is expanded, and the terms of second and third order are bounded by their largest absolute values. Between the inner interval and an end of the interval of integration there is a strip whose width is an affine function of the coordinates plus an error. It is added if no other end can lie there. The omitted parts have a nonnegative contribution, so the sum is a lower bound for $K$. If the distance of the two points can be smaller than $0.045$, or if $|\omega|$ can be $\frac12$ or more, $K$ is not used.

\paragraph{(D2).} The interval of all directions of the connecting line on the box is divided at the directions $\tau_i$. For a fixed position the expression in (D2) is a sinusoidal function of the direction on each part. So it is positive on the whole part if it is positive at both ends, and the program checks the affine lower bounds there.

\paragraph{Lists of pairs.} A pair of directions that satisfies (D1) on a box satisfies it on every part of the box, so it is not checked again. The same is true for (D2). If pairs remain, the box is divided into halves, and the remaining pairs are handed on, together with the parts of (D2) that have not been verified and with the information whether $K$ has been used for any pair on a larger box. If $K$ has been used, (D2) must be verified. The program stops with an error if it would use $K$ without this.

\paragraph{Domain.} The pairs are divided into three regions: \texttt{near} ($\gr,\gr'\le r_L$), \texttt{mid} ($\gr,\gr'\le8$, and at least one is larger than $r_L$; here $K=0$) and \texttt{far} (at least one is larger than $8$). At the beginning the regions \texttt{near} and \texttt{mid} are covered by $649\,605$ and $1\,034\,495$ boxes. In the region \texttt{far} the multipliers of the element that is far away do not depend on its position. There are $1620$ pairs of an element $g$ and a box for the other element. The position of the far element is described by its direction and $1/|z'|$, which may be $0$. The functions $V_l$ of the near element are bounded by their maxima over the lines that can meet the far one. If necessary, the box, the interval for the direction or that for $1/|z'|$ is divided. If both elements are far away, both terms are bounded in this way, with $1800$ intervals for the direction and $240$ for $1/|z'|$.

\paragraph{Rounding errors.} The program uses IEEE double precision without contraction to fused operations. We assume that the errors of the functions $\sin$, $\cos$, $\tan$, $\arctan$, $\operatorname{atan2}$, $\exp$ and $\operatorname{hypot}$ of the standard library are at most $4\cdot2^{-53}$ times the result. The program requires $V\le256$ when it reads the certificate. A value $\Rf(i,j)$ is a sum with at most $400$ operations, and the sum of the absolute values of its terms is at most $1000$; a value $K$ is a sum of nonnegative terms and is at most $2$. All errors together are less than $10^{-9}$, and the program subtracts $10^{-7}$ from every lower bound.

\end{document}